\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=142mm,textheight=220mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={Maximizers of the first Steklov eigenvalue in genus two},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Spectral geometry and free boundary minimal surfaces},
bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\TT}{\mathcal T}

\newcommand{\cU}{\mathcal U}
\newcommand{\grad}{\nabla}
\newcommand{\dvol}{\,dv_g}
\newcommand{\dm}{\,d\mu}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Sym}{Sym}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Maximizers of the first Steklov\\[3pt]
eigenvalue in genus two\par}
\end{center}
\begin{abstract}
We prove that a smooth metric maximizes the first positive Steklov eigenvalue times boundary length on every compact connected orientable surface of genus two with nonempty boundary. For each $b\ge1$ the supremum strictly exceeds that for genus one with $b+1$ boundary components. We prove the genus-one case of Petrides' Conjecture 0.1 on simultaneous separation by conformal first eigenmaps. The proof applies whenever the combined span of the coordinate functions has dimension at most six.

We compute the first-order splitting of the first positive Steklov eigenvalue under attachment of several shrinking strips with zero boundary mass on the new sides. Interior metric and boundary density variations at the same scale give a dual formula in terms of conformal first eigenmaps. To obtain strict improvement we study pairs of locally spanning spherical curves under a convex family of linear transformations preserving position and velocity norms. In dimension six the largest possible space of quadratic forms vanishing on the tangent lines forces both curves onto a common rational normal quintic in projective space.
\end{abstract}

\section[The genus gap]{The genus gap}
Let $N_{\gamma,b}$ denote the compact connected orientable surface of genus $\gamma$ with $b\ge1$ boundary circles. For a smooth Riemannian metric $g$ let $\sigma_1(g)$ be the smallest positive $\sigma$ for which
\begin{equation}\label{eq:Stek}
 \Delta_g u=0\quad\text{in }N,\qquad
 \partial_{\nu_g}u=\sigma u\quad\text{on }\partial N
\end{equation}
has a nonzero solution. The normal points outwards. Put
\[
 \overline\sigma_1(g)=\sigma_1(g)\operatorname{Length}_g(\partial N),
 \qquad
 \Sigma(\gamma,b)=\sup_{g\text{ on }N_{\gamma,b}}\overline\sigma_1(g).
\]
The product is invariant under constant scaling of the metric. It is bounded above for fixed topology by the conformal mapping estimates of Fraser and Schoen \cite{FS1}, see also \cite{GPbounds,GPsurvey,CGGS}.

\begin{thm}\label{thm:main}
For every $b\ge1$,
\begin{equation}\label{eq:gap}
 \Sigma(2,b)>\Sigma(1,b+1).
\end{equation}
A smooth metric attains $\Sigma(2,b)$. There is a branched free boundary minimal immersion of $N_{2,b}$ in a Euclidean unit ball by first Steklov eigenfunctions. The ball may be taken to have dimension at most ten.
\end{thm}

This gives the genus-two existence result in the problem
\href{https://www.proofatlas.ai/open-problems/\#problem-maximization-of-the-first-steklov-eigenvalue-on-surfaces}{\emph{Maximization of the first Steklov eigenvalue on surfaces}},
entry 485 on the ProofAtlas list of January 1, 2027. The numerical values, classification of the extremal metrics and the existence question in all higher genera lie outside the conclusion. We obtain an additional strict inequality $\Sigma(2,b+1)>\Sigma(2,b)$ for every $b$.

\subsection{One pair for a whole family}
Normalize boundary length to one and let $E$ be the real eigenspace in \eqref{eq:Stek} at $\sigma=\sigma_1(g)$. Let $\cU(g)$ consist of the maps $U=(u_1,\ldots,u_d)$, with $d$ any positive integer, such that $u_i\in E$ and
\begin{equation}\label{eq:conformal}
 |U|^2=1\ \text{on }\partial N,\qquad
 \sum_{i=1}^d du_i\otimes du_i=\tfrac12 |dU|_g^2\,g
       \ \text{on }N .
\end{equation}
The latter equation allows branch points. Define $V(g)\subset E$ to be the linear span of the coordinates of all these maps.

\begin{thm}\label{thm:sep}
Suppose $\dim V(g)\le6$. Given two distinct boundary circles $C,D$, there are nonempty open arcs $I\subset C$, $J\subset D$ and $\epsilon>0$ such that
\[
 |U(p)-U(q)|\ge\epsilon
 \qquad(p\in I,\ q\in J,\ U\in\cU(g)).
\]
The conclusion holds on every orientable surface of genus zero or one with at least two boundary circles.
\end{thm}

In particular this proves Conjecture 0.1 of Petrides \cite{Pgeo} for the orientable genus-one case, with the same pair working for every map. The order of the quantifiers is important. For an individual $U$, any fixed $p$ has only finitely many partners $q$ on the second boundary circle with $U(p)=U(q)$, since the boundary restrictions are regular curves. An uncountable family could in principle cover the entire product by such coincidences. Even searching a basis of $E$ for individual functions separating the two points does not address this issue.

\subsection{Strategy and dependence on existence results}
We use the following compactness theorem as an external input. We state it in the form of \cite[Theorem 1.9]{KKMS}, due to Petrides \cite{PJD}.
\begin{thm}[Petrides]\label{thm:compact}
Suppose that the following two strict inequalities hold whenever the expressions on their right are defined for surfaces with nonempty boundary and nonnegative genus,
\begin{align*}
 \Sigma(\gamma,b)&>\Sigma(\gamma,b-1) &&(b>1),\\
 \Sigma(\gamma,b)&>\Sigma(\gamma-1,b+1) &&(\gamma>0).
\end{align*}
Then the supremum is attained, allowing the metric induced by a branched free boundary minimal immersion by first eigenfunctions.
\end{thm}
For our application a smooth conformal representative with the same boundary measure will suffice. We explain this passage in Section~\ref{sec:end}. The second comparison in this theorem changes both integer parameters. For example $N_{2,1}$ must be compared with $N_{1,2}$.

The argument builds strict inequalities from a regular metric on the simpler surface. Sections~\ref{sec:model} and \ref{sec:split} compute a spectral expansion for several simultaneous attachments. Section~\ref{sec:dual} shows that the coefficient of the gain, optimized over first-order variations, is the least total squared separation in \eqref{eq:conformal} with explicit positive weights. The same-circle comparison follows at once. For distinct circles, Sections~\ref{sec:curves}--\ref{sec:five} prove a separation theorem for two spherical curves. Section~\ref{sec:nodal} supplies a direct proof of the multiplicity estimate needed for two or more boundary components. Section~\ref{sec:end} assembles the comparisons starting with the disk. In particular, no strict comparison for a shrinking strip is taken as an input.

\section[Related work]{The comparison problem in the literature}\label{sec:lit}
\subsection{Maximization and eigenmaps}
The disk inequality of Weinstock \cite{Wein} is the starting point. The connection with free boundary minimal surfaces and the geometry of the critical catenoid is developed by Fraser and Schoen \cite{FS1,FS2,FSsurvey}. For the relation between spectral extremality and harmonic maps in a wider setting see Karpukhin and M\'etras \cite{KM} and Petrides and Tewodrose \cite{PT}. The convex argument below is especially short for the first eigenvalue because positivity of a quadratic form on the entire first eigenspace is sufficient. At a larger index one must distinguish branches on either side of that index in a multiple cluster. See also Fraser and Schoen \cite{FShigher} on higher eigenvalue optimization.

Degeneration of conformal classes is a different issue from strict improvement of a test metric. It enters the existence theorem through its compactness alternative. See \cite{PJD,Med} for the Steklov setting. For related work on closed surfaces see Petrides \cite{Pclosed}, Karpukhin and Stern \cite{KSmin} and Karpukhin, Petrides and Stern \cite{KPS}. The passage from many boundary components to a closed surface studied in \cite{GL,KSlimit} concerns a different limit from the fixed finite number of attachments used here.

\subsection{Scope of earlier assertions}
Existence in general topology was asserted in the preprints of Karpukhin \cite{Kmax} and Matthiesen and Petrides \cite{MP}. A precise account of the status of strip arguments is given by Karpukhin, Kusner, McGrath and Stern \cite[Section 1.3]{KKMS}. In particular their discussion addresses Fraser and Schoen \cite[Proposition 4.3]{FS2} and the step at \cite[(6.35)]{MP}. Petrides \cite{Pgeo} formulates the simultaneous separation question explicitly. The introduction of \cite{Piso} also discusses the range of topologies for which global existence is known. We make no priority claim on the basis of a comparison of theorem statements alone.

Two distinctions matter for the proof. First, a comparison with $\Sigma(\gamma-1,b)$ would leave a gap in the application of Theorem~\ref{thm:compact}. Second, the family in the criterion in \cite[Proposition 1.10]{KKMS} can include maps for which conformality has not been imposed. We use the interior metric variations in the proof of Section~\ref{sec:dual} precisely to impose the full tensor identity. This permits the use of a second quadratic condition on boundary velocities. The conclusion for genera zero and one in \cite[Corollary 1.11]{KKMS} is consistent with the first two steps of our induction. We give those steps to isolate every strict comparison from the compactness input.

\subsection{Geometry, symmetry and multiplicity}
Embedded examples obtained by equivariant optimization \cite{KKMS} involve additional structure. A maximizing problem over all smooth metrics has no prescribed symmetry group. Likewise the geometry of nodal sets on free boundary minimal surfaces in a three-ball \cite{KusMcG,LM} and the numerical constructions for tori in \cite{CO} suggest interesting candidates but impose no target dimension on all the maps in \eqref{eq:conformal}. Our bound concerns the dimension of a span, which can exceed the dimension required for an individual map. Related questions about equivariance and spectral representations occur in \cite{AFG}.

The relevant low-dimensional multiplicity estimate is closely related to the proof of Jammes \cite[Section 5.3, p.~22 of the preprint]{Jam}. In the torus argument there, multiplicity at least seven gives a two-dimensional family with a triple zero, and every boundary circle is collapsed. This upper-bound argument uses no lower threshold on the number of circles. The exact multiplicity problem includes a lower bound and can be sensitive to the number of boundary circles. Here the upper bound six on a torus with precisely two circles is indispensable. We include the argument, treating the possible collision of boundary zeros during a rotation of the interior nodal lines. For the broader nodal graph method see Besson \cite{Bess} and Karpukhin, Kokarev and Polterovich \cite{KKP}. For quantitative nodal results under analyticity assumptions see \cite{PST}. Our boundary metrics are smooth.

\subsection{Local perturbations}
Several features of the analysis have parallels in the literature on domains with small obstacles or varying boundary conditions. In particular, capacities and the splitting of multiple eigenvalues occur in \cite{AFHL,FNO,ALM}. The Steklov problem on dumbbells \cite{BHM} illustrates the importance of mass on a thin boundary. In our comparison the new sides may be assigned arbitrarily small mass. The old surface stays connected and each attachment has two small end intervals. We can therefore derive the precise coefficient from two half-annuli and a rectangle. Approximation of the resulting measure is a simple instance of the variational continuity theory of \cite{GKL}. Section~\ref{sec:model} gives the needed details to keep the order of limits explicit.

\section[The attached surface]{The attached surface and its boundary measure}\label{sec:model}
\subsection{Energies and variations}
Fix a smooth metric $g$ on a compact connected surface $N$ with boundary length one. Write $\mu=ds_g$, and take $\sigma,E$ as in Section 1. Use the real scalar product
\[
 \langle f,h\rangle_\mu=\int_{\partial N}fh\dm
\]
on $E$. For a probability measure $\eta$ on a boundary write $\Var_\eta(u)=\int u^2\,d\eta-(\int u\,d\eta)^2$. The basic variational inequality is
\begin{equation}\label{eq:base}
 D_0(u):=\int_N|du|_g^2\dvol\ \ge\ \sigma\Var_\mu(u)
 \qquad(u\in H^1(N)).
\end{equation}
A boundary integral of an $H^1$ function always uses its trace. See \cite{GPsurvey,CGGS} for this formulation and the Steklov min--max principle. The polarized form of $D_0$ satisfies $D_0(f,u)=\sigma\langle f,u\rangle_\mu$ for all $f\in E$, by \eqref{eq:Stek}.

Let $H$ be a smooth symmetric covariant two-tensor supported in the interior, and $\phi$ a smooth function on $\partial N$ with $\int\phi\dm=0$. Denote the Dirichlet energy for $g+\tau H$ by $D_\tau$. Write
\begin{align}
 B_H(u)&=\int_N\left(\tfrac12\tr_g H\,|du|_g^2
                -H(\grad_g u,\grad_g u)\right)\dvol,\label{eq:B}\\
 A_{H,\phi}(u)&=B_H(u)-\sigma\int_{\partial N}\phi u^2\dm.\label{eq:A}
\end{align}
Expansion of the inverse metric and the volume element gives
\begin{equation}\label{eq:energy}
 D_\tau(u)=D_0(u)+\tau B_H(u)+O_H(\tau^2 D_0(u)).
\end{equation}
In orthonormal coordinates at a point the first-order term in the inverse metric is $-H$ and that in the volume density is $\tr H/2$. Remainders are uniform by compactness. We keep $H$ and $\phi$ fixed when taking the geometric limit.

\subsection{The joining construction}
Choose $k\ge1$ disjoint pairs $(p_i,q_i)$ of distinct boundary points, with all $2k$ points different. For each point take a boundary isothermal coordinate with the point at the origin of a Euclidean half-disk, the boundary on the real axis. Use disjoint charts avoiding $\operatorname{supp}H$. In each chart the original metric is conformal to the Euclidean metric. A smooth conformal factor supported in these charts makes it flat on smaller half-disks without changing the energy. Continue to use the original $\mu$ for boundary integration.

Let $0<a<1$, $L=\log(1/a)$ and $\tau=L^{-1}$. At each point remove from the \emph{boundary measure} the interval of coordinate length $a$ centered at zero. Attach the ends of
\[
 R_{i,a}=[0,a\rho_{i,a}]\times[-a/2,a/2],\qquad
 \rho_{i,a}\ge1,\qquad
 \lim_{a\downarrow0}\rho_{i,a}/L=\ell_i\in[0,\infty)
\]
at the intervals belonging to $p_i$ and $q_i$, by coordinate isometries. On an oriented surface choose the identifications to preserve orientability. Denote the joined surface by $N_a$. Let $D_R$ be the sum of the Euclidean energies on all the rectangles. On the part $F_a$ of the old boundary that remains prescribe the probability
\begin{equation}\label{eq:weight}
 d\mu_a=M_a^{-1}(1+\tau\phi)\mathbf1_{F_a}\dm,\qquad
 M_a=\int_{F_a}(1+\tau\phi)\dm=1+O(a).
\end{equation}
The new long sides carry zero mass. For small $a$ the density on $F_a$ is positive.

\begin{lem}\label{lem:smooth}
For fixed small $a$ the energy $D_\tau+D_R$ and probability $\mu_a$ define a discrete positive Steklov spectrum by the min--max principle modulo constants. For every fixed finite initial segment, the eigenvalues are limits of those of smooth metrics of boundary length one on the same joined surface.
\end{lem}
\begin{proof}
Across the interiors of the seams one uses Euclidean charts. Every endpoint has total angle $3\pi/2$. The power map $\zeta=z^{2/3}$ on this sector is a half-disk chart, and these charts with the ordinary isothermal charts define a smooth bordered conformal surface. Take any smooth metric in that conformal class. Conformal invariance in dimension two identifies its energy with the stated sum, first away from the endpoints and then by integration. Pullback of an $H^1$ function to either of the original pieces has finite energy, and finite local $L^2$ norm since $|dz/d\zeta|$ is bounded. The traces agree on the seams. Conversely the bounded trial functions below, piecewise $H^1$ with agreeing traces, give $H^1$ functions in the smooth charts. Indeed away from the corners this is the Sobolev gluing property. At a corner boundedness and finite energy suffice, by testing weak derivatives with a cutoff removing a disk of radius $\delta$ whose gradient has $L^1$ norm $O(\delta)$.

In the straightened chart, old arclength has density bounded by a constant times $|\zeta|^{1/2}$ along the old ray. Thus $\mu_a$ has bounded density with respect to smooth arclength $ds$. Choose smooth positive probability densities converging to it in $L^2(ds)$. Each is the boundary length density of a smooth conformal metric, by smooth extension of its logarithm.

For clarity, use as Hilbert space the $H^1$ functions modulo constants on the fixed smooth joined surface, with the energy norm. Representatives of volume mean zero have bounded $H^1$ norm on the unit ball by Poincar\'e. The trace map to $L^2(ds)$ is compact and to $L^4(ds)$ is bounded, by the trace theorem and the one-dimensional Sobolev embedding. Variance gives a compact nonnegative quadratic form for every bounded density under consideration. Its rank is infinite since the density is positive on an open arc. The forms converge uniformly on the unit ball, by H\"older applied to both boundary moments. Hence their $j$th largest positive eigenvalues converge by min--max. Taking reciprocals gives the assertion for the $j$th positive Steklov eigenvalues. A possible kernel of the boundary form causes no problem in taking these finite reciprocals.
\end{proof}

Write the resulting eigenvalues as $\lambda_{1,a}\le\lambda_{2,a}\le\cdots$, counting multiplicities and omitting the constant eigenvalue. For a fixed finite set of indices Lemma~\ref{lem:smooth} permits a smooth approximation with errors smaller than $L^{-2}$ separately at every $a$. Uniform trace constants on the degenerating family $N_a$ are unnecessary. All trace estimates used below with constants independent of $a$ take place on the fixed original surface or a rescaled half-disk.

\section[First-order splitting]{First-order splitting at a multiple eigenvalue}\label{sec:split}
Write $m=\dim E$. For the chosen pairs define the quadratic form
\begin{equation}\label{eq:cost}
 C(f)=\sum_{i=1}^k c_i\big(f(p_i)-f(q_i)\big)^2,\qquad
 c_i=\frac1{2/\pi+\ell_i},\qquad f\in E.
\end{equation}
All point evaluations are on smooth eigenfunctions. The next statement describes the effect of the attachment before any optimization in $H,\phi$.

\begin{thm}\label{thm:split}
Let $\beta_1\le\cdots\le\beta_m$ be the eigenvalues on $(E,\langle\ ,\ \rangle_\mu)$ of $Q=C+A_{H,\phi}|_E$. Then for $1\le j\le m$,
\begin{equation}\label{eq:split}
 \lim_{a\downarrow0} L(\lambda_{j,a}-\sigma)=\beta_j .
\end{equation}
The same conclusion holds for a choice of smooth metrics of boundary length one on $N_a$.
\end{thm}

The coefficient $c_i$ reflects the energy needed to adjust two end values. For real $\alpha,\delta$ one has
\begin{multline}\label{eq:min}
 \min_{s,t}\left\{\pi(s-\alpha)^2+\pi(t-\delta)^2
                        +\frac{(s-t)^2}{\ell}\right\}\\
 =\frac{(\alpha-\delta)^2}{2/\pi+\ell}.
\end{multline}
At $\ell=0$ the last term requires $s=t$ and then contributes zero. For $\ell>0$ write $\alpha-\delta=(\alpha-s)+(s-t)+(t-\delta)$ and apply weighted Cauchy--Schwarz. Equality makes these three increments proportional to $1/\pi,\ell,1/\pi$ in that order. This also gives the minimizing pair for $\ell=0$ and shows linear dependence on $(\alpha,\delta)$ for every $\ell$.

\subsection{Trial spaces}
For $f\in E$ and each pair take $(s_i,t_i)$ minimizing \eqref{eq:min} with $(\alpha,\delta)=(f(p_i),f(q_i))$ and $\ell=\ell_i$. Fix a common small coordinate radius $R>0$ so that the corresponding half-disks are disjoint and flat for the energy, and avoid the support of $H$. Near a marked point $p$ with prescribed value $s$ use
\[
 \chi_a(r)=
 \begin{cases}
  1 & 0\le r\le a,\\
  \log(R/r)/\log(R/a)&a<r<R,\\
  0&r\ge R .
 \end{cases}
\]
On $N$ use $u=f+w$ where the contribution of this point to $w$ is $\chi_a(s-f)$. Contributions have disjoint supports. On each rectangle extend linearly between the two constant end values. This defines a linear assignment of functions on $N_a$.

Here and in the rest of the upper bound take $\|f\|_\mu=1$. All estimates are uniform since $E$ is finite-dimensional and consists of smooth functions. On a single half-disk,
\begin{equation}\label{eq:cut}
 \int|\grad\chi_a|^2=\frac{\pi}{\log(R/a)},\qquad
 \int \chi_a^2+\int r^2|\grad\chi_a|^2=O(L^{-2}).
\end{equation}
The first integral follows by integration of $dr/r$ with angle $\pi$. For the second estimate use the integrability of $r\log^2(R/r)$ and the area bound on the inner half-disk. The boundary integral of $\chi_a^2$ along the diameter is also $O(L^{-2})$, using integrability of $\log^2(R/r)$ there. Since $f-f(p)=O(r)$ in this chart, the gradient of $\chi_a(f-f(p))$ has $L^2$ norm $O(L^{-1})$. Consequently
\begin{align}
 D_0(w)&=\frac{\pi}{L}\sum_{p}(s_p-f(p))^2+o(L^{-1}),
   &\|w\|_{L^2(\mu)}&=O(L^{-1}),\label{eq:wupper}\\
 D_R&=\sum_i (s_i-t_i)^2/\rho_{i,a}.\label{eq:rectupper}
\end{align}
The sum in \eqref{eq:wupper} runs over all marked points with their respective values. The terms with $\ell_i=0$ in \eqref{eq:rectupper} vanish exactly. For the others $L/\rho_{i,a}\to1/\ell_i$. Equations \eqref{eq:min} and \eqref{eq:wupper}--\eqref{eq:rectupper} give $D_0(w)+D_R=L^{-1}C(f)+o(L^{-1})$.

The mass removed from bounded trial functions changes either moment by $O(a)$. Their mean in \eqref{eq:weight} is $O(L^{-1})$. Hence
\[
 \Var_{\mu_a}(u)=1+2\langle f,w\rangle_\mu
         +L^{-1}\int_{\partial N}\phi f^2\dm+o(L^{-1}).
\]
The energy cross term $2D_0(f,w)=2\sigma\langle f,w\rangle_\mu$ cancels the corresponding first-order change of the denominator. Using \eqref{eq:energy}, with $B_H(u)=B_H(f)$ because of the supports, gives
\begin{equation}\label{eq:upper}
 \frac{D_\tau(u)+D_R}{\Var_{\mu_a}(u)}
       =\sigma+L^{-1}Q(f)+o(L^{-1}).
\end{equation}
In particular this assignment is injective modulo constants for small $a$. Apply min--max to the image of the span of the first $j$ orthonormal eigenvectors of $Q$. This gives the upper limit in \eqref{eq:split}.

\subsection{Compactness at the scale of the correction}
Take an arbitrary sequence $a\downarrow0$ and functions on $N_a$ of $\mu_a$-mean zero, second moment one and energy at most $\sigma+O(L^{-1})$. Write $u$ for the restriction to $N$ and $D_R$ for their total rectangle energy.

\begin{lem}\label{lem:approx}
Let $v$ be the $L^2(\mu)$ projection of the trace of $u$ onto the traces of $E$, identified with its extension in $E$. Then
\begin{equation}\label{eq:approx}
 \|u-v\|_{H^1(N)}=O(L^{-1/2}),\qquad D_R=O(L^{-1}).
\end{equation}
Passing to a subsequence, $v\to f$ smoothly on $N$ for some $f\in E$ of norm one.
\end{lem}
\begin{proof}
Uniform ellipticity bounds the gradients on $N$. On a fixed retained arc the boundary $L^2$ norms are bounded by \eqref{eq:weight}. Together these bound the $H^1(N)$ norms. Indeed, after subtracting the volume mean, Poincar\'e and the trace bound control the trace on that arc, which then bounds the subtracted constant. The $L^4$ trace estimate on $N$ gives $O(a^{1/2})$ for integrals of $u^2$ or $|u|$ over all removed intervals. Thus
\begin{align}
 \int_{\partial N}u\dm&=O(L^{-1}),\nonumber\\
 \Var_\mu(u)&=1-L^{-1}\int_{\partial N}\phi u^2\dm+o(L^{-1}).
 \label{eq:oldmass}
\end{align}
From \eqref{eq:energy} and \eqref{eq:base},
\begin{equation}\label{eq:deficit}
 0\le D_0(u)-\sigma\Var_\mu(u)+D_R=O(L^{-1}).
\end{equation}
Each summand, grouping the first two into the Rayleigh deficit, is nonnegative. The deficit of $w=u-v$ equals that of $u$ by the eigenfunction identity. Write $\sigma_*$ for the next distinct positive Steklov eigenvalue of $g$. Since $w$ is orthogonal to $E$ in boundary measure, min--max after removing its constant gives
\[
 D_0(w)-\sigma\Var_\mu(w)\ge(1-\sigma/\sigma_*)D_0(w).
\]
This inequality holds for all such $H^1$ functions, by harmonic replacement or the variational principle modulo constants. The mean of $w$ equals that of $u$. Poincar\'e with the boundary mean therefore proves \eqref{eq:approx}. The norm of $v$ tends to one by \eqref{eq:oldmass}, and finite dimensionality gives the desired convergence.
\end{proof}

\subsection{The lower bound at an attachment}
An $H^1$ error of size $L^{-1/2}$ can have order-one averages on intervals of length $a$. We retain their energy cost. Pass to a subsequence as in Lemma~\ref{lem:approx}, and assume
\[
 W_a=\sqrt L\,(u-v)\rightharpoonup W\quad\text{in }H^1(N),
 \qquad W_a\longrightarrow W\quad\text{in }L^2(\mu).
\]
The latter convergence follows from trace compactness. For a function $w$ in a half-disk let $m_w(r)$ be its semicircle average at radius $r$. By the fundamental theorem of calculus for the angular mean and Cauchy--Schwarz,
\begin{equation}\label{eq:ann}
 \int_{a<|z|<R,\ \Im z>0} |\grad w|^2
 \ \ge\ \frac{\pi\big(m_w(R)-m_w(a)\big)^2}{\log(R/a)} .
\end{equation}
Indeed the radial part of the energy is at least $\pi\int_a^R |m_w'(r)|^2r\,dr$. These statements extend to $H^1$ by approximation and traces on the two semicircles. If $d_w(a)$ is the coordinate average along the centered diameter interval of length $a$, then
\begin{equation}\label{eq:disk}
 |m_w(a)-d_w(a)|\le K\|\grad w\|_{L^2(\{|z|<a,\ \Im z>0\})}.
\end{equation}
On the unit half-disk subtract the area mean and use Poincar\'e and the trace theorem. Rescaling preserves both averages and the energy.

Apply these inequalities to $w=u-v$. For fixed $R$ one has $m_w(R)\to0$, and \eqref{eq:ann} bounds $m_w(a)$ independently of $a$. By \eqref{eq:disk}, $m_w(a)-d_w(a)\to0$. At each marked point $p$, $d_v(a)\to f(p)$ by smooth convergence. We may consequently extract a single subsequence on which all $d_u(a)$ tend to finite values $s_p$. These values are defined by the end intervals alone, independently of $R$. It follows that the lower limit of $L$ times the energy of $w$ in the half-disk of radius $R$ is at least $\pi(s_p-f(p))^2$.

On the $i$th rectangle, the average across its width has derivative with squared integral at most the energy divided by $a$. Its two end averages agree with $d_u(a)$ at the paired points by trace matching, also if one coordinate is reversed. Thus the energy is at least the square of the difference of the two averages divided by $\rho_{i,a}$. Upon multiplying by $L$, this gives a lower limit at least
\[
 \frac{(s_{p_i}-s_{q_i})^2}{\ell_i}.
\]
If $\ell_i=0$, \eqref{eq:approx} forces equality of the two limiting end values, in accord with the convention of \eqref{eq:min}.

\subsection{The remaining bulk energy and min--max}
Let $N^R$ be the complement of all the half-disks of radius $R$. Weak lower semicontinuity applied to $W_a$ there gives
\[
 \liminf L\big(D_0(w)+D_R\big)
       \ge \int_{N^R}|dW|_g^2\dvol+C(f),
\]
using \eqref{eq:min} at each pair. Let $R\downarrow0$. The integral increases to $D_0(W)$, and strong convergence of the traces gives $L\Var_\mu(w)\to\Var_\mu(W)$. By \eqref{eq:base}, the limiting bulk deficit is nonnegative. Recalling that the deficit is unchanged on subtracting $v$, we obtain
\begin{equation}\label{eq:bulk}
 \liminf L\big(D_0(u)-\sigma\Var_\mu(u)+D_R\big)\ge C(f).
\end{equation}
Retaining the bulk term until this step is essential. The unscaled deficit alone would not allow one to discard the variance of $w$ at order $L^{-1}$.

From \eqref{eq:oldmass}, \eqref{eq:energy} and $u\to f$ strongly in $H^1(N)$, the corresponding lower bound for $L(D_\tau(u)+D_R-\sigma)$ is $Q(f)$. To apply it to index $j$, choose an orthonormal eigenbasis $e_1,\ldots,e_m$ of $Q$ in increasing order. On the span of the first $j$ positive eigenfunctions on $N_a$, represented with weighted mean zero, impose the $j-1$ homogeneous linear conditions
\[
 \langle u,e_h\rangle_\mu=0\qquad(1\le h<j)
\]
on the old restriction. A nonzero choice exists, and its second moment can be normalized to one. Its energy is at most $\lambda_{j,a}$ and obeys the hypothesis of Lemma~\ref{lem:approx} by \eqref{eq:upper}. Along a sequence realizing the lower limit extract the above subsequences. Then $f$ is orthogonal to $e_1,\ldots,e_{j-1}$, so $Q(f)\ge\beta_j$. This proves the lower bound in Theorem~\ref{thm:split}. Lemma~\ref{lem:smooth} gives its last assertion.

\section[Duality and eigenmaps]{Optimizing the variation and recovering eigenmaps}\label{sec:dual}
Identify real quadratic forms on $E$ with symmetric endomorphisms by the scalar product $\langle\ ,\ \rangle_\mu$. The image
\[
 \mathcal A=\{A_{H,\phi}|_E:H,\phi\text{ as in Section~\ref{sec:model}}\}
\]
is a linear subspace of a finite-dimensional space. Write $P\ge0$ for positive semidefiniteness. Consider the compact set, possibly empty,
\[
 \mathcal K=\{P\ge0:\tr P=1,\ \tr(PA)=0\text{ for all }A\in\mathcal A\}.
\]

\begin{lem}\label{lem:dual}
For every symmetric $C$ on $E$,
\[
 \sup_{A\in\mathcal A}\lambda_{\min}(C+A)
       =\min_{P\in\mathcal K}\tr(PC),
\]
where the empty minimum means $+\infty$.
\end{lem}
\begin{proof}
For any $P\in\mathcal K$ the trace pairing with $P$ is at least the smallest eigenvalue of $C+A$, and equals $\tr(PC)$. Conversely let $t$ be strictly below the right side. If $C-tI+\mathcal A$ misses the open cone of positive definite matrices, separation in the space of symmetric matrices gives a nonzero symmetric $P$ satisfying
\[
 \tr(P(C-tI+A))\le\tr(PB)\quad(A\in\mathcal A,\ B>0).
\]
By scaling $A$ with both signs, $P$ annihilates $\mathcal A$. Scaling $B$ by arbitrary positive factors gives $P\ge0$ and $\tr(P(C-tI))\le0$. Dividing by $\tr P>0$ contradicts the choice of $t$. Hence some $C+A$ has smallest eigenvalue greater than $t$.
\end{proof}

\begin{prop}\label{prop:formula}
For the form $C$ in \eqref{eq:cost}, the optimal first-order coefficient of improvement is
\begin{equation}\label{eq:formula}
 \sup_{H,\phi}\ \lim_{a\downarrow0}L(\lambda_{1,a}-\sigma)
   =\inf_{U\in\cU(g)}\sum_i c_i |U(p_i)-U(q_i)|^2.
\end{equation}
If $\cU(g)$ is nonempty, the infimum is attained by a map into $\R^m$.
\end{prop}
\begin{proof}
For a positive semidefinite $P$ of trace one, write
\[
 P=\sum_{\alpha=1}^d u_\alpha\otimes u_\alpha,\qquad
  \sum_\alpha\|u_\alpha\|_\mu^2=1,
\]
where $u\otimes u$ acts by $f\mapsto\langle f,u\rangle_\mu u$. One may use $d=m$ by the spectral theorem, including zero terms. Set $U=(u_\alpha)_\alpha$. The condition $\tr(PA_{0,\phi})=0$ for every mean-zero $\phi$ says that $|U|^2$ is constant on the whole boundary. The trace normalization fixes that constant at one. The condition $\tr(PA_{H,0})=0$ for every interior $H$ reads
\[
 \int_N\left\langle H,\tfrac12 |dU|_g^2g-
                     \sum_\alpha du_\alpha\otimes du_\alpha\right\rangle_g\dvol=0 .
\]
The tensor vanishes pointwise in the interior by smoothness and localization, hence also up to the boundary. Conversely every $U\in\cU(g)$ gives $P\in\mathcal K$ by these identities. Finally $\tr(PC)=\sum_\alpha C(u_\alpha)$ is the displayed weighted separation. Apply Theorem~\ref{thm:split} and Lemma~\ref{lem:dual}, and use compactness of $\mathcal K$ for attainment.
\end{proof}

\begin{cor}\label{cor:gain}
If no $U\in\cU(g)$ identifies every chosen pair, the smooth normalized supremum on the attached topology is strictly greater than $\sigma$.
\end{cor}
\begin{proof}
The right side of \eqref{eq:formula} is positive, with the empty family allowed. Choose a fixed variation with strictly positive limiting coefficient. Smooth approximation in Theorem~\ref{thm:split} gives metrics of boundary length one with first eigenvalue strictly greater than $\sigma$ for all sufficiently small $a$.
\end{proof}

For a single square and zero variation the form $C$ has rank at most one. When $m>1$, \eqref{eq:split} therefore gives zero first-order change of the first eigenvalue for that test. The supremum over variations in \eqref{eq:formula} is what makes separation by \emph{maps} sufficient.

\subsection{Regularity on the boundary}
A member of $\cU(g)$ maps the interior to the open unit ball. Indeed $\Delta_g|U|^2=2|dU|_g^2$ with the divergence convention for the Laplacian. Constancy is excluded by the positive eigenvalue and boundary norm. The strong maximum principle applies. In arclength $s$ on any boundary circle the tensor identity gives
\begin{equation}\label{eq:speed}
 |\partial_s U|=|\partial_{\nu_g}U|=\sigma,\qquad
 \partial_{\nu_g}U=\sigma U.
\end{equation}
Thus there are no boundary branch points. In an interior complex isothermal coordinate $\partial_z U$ is a holomorphic vector and conformality means its complex bilinear square vanishes. Its common zeros are isolated. Away from them the map is a conformal harmonic immersion, hence minimal by the mean curvature formula. Equation~\eqref{eq:speed} gives free boundary contact with the unit sphere.

\begin{cor}\label{cor:same}
Joining two sufficiently close distinct points of a single boundary circle by an orientable strip gives a topology whose normalized supremum exceeds $\sigma$.
\end{cor}
\begin{proof}
The assertion is immediate from Corollary~\ref{cor:gain} if the family is empty. Otherwise the finite-dimensional space $E$ has a bound
$\|\partial_s^2 u\|_\infty\le K\|u\|_\mu$. Since $\sum\|u_\alpha\|_\mu^2=1$, this gives $|\partial_s^2 U|\le K$ independently of target dimension. Taylor's formula and \eqref{eq:speed} give
\[
 |U(s+h)-U(s)|\ge\sigma |h|-\tfrac12 K h^2 .
\]
Choose a small nonzero $h$ on a single arclength chart and use Corollary~\ref{cor:gain}.
\end{proof}

\section[Two spherical curves]{Two spherical curves and a family of forms}\label{sec:curves}
We now isolate the finite-dimensional problem. In Sections~\ref{sec:curves}--\ref{sec:five}, $m$ denotes the dimension of the ambient vector space of the curves. It may be smaller than $\dim E$. Let $x,y$ be smooth periodic curves in $\R^m$, each locally spanning in the sense that its values on every nonempty open parameter interval span $\R^m$. Assume both have unit norm and unit speed. For either curve write $z$ for its position and use primes for derivatives in its own parameter. Set
\begin{align}
 \PP&=\{P\in\Sym_m(\R):P\ge0,\ 
              z^tPz=(z')^tPz'=1\text{ for }z=x,y\},\label{eq:P}\\
 \TT&=\{S\in\Sym_m(\R):
              z^tSz=(z')^tSz'=0\text{ for }z=x,y\}.\label{eq:T}
\end{align}
Thus $\PP$ is the intersection of the positive semidefinite cone with $I+\TT$. It contains $I$ as a relative interior point.

\begin{thm}\label{thm:curves}
If $m\le6$, there are parameters $s,t$ such that
\begin{equation}\label{eq:sep}
 P(x(s)-y(t))\ne0\quad\text{for every }P\in\PP .
\end{equation}
The squared distances $(x(s)-y(t))^tP(x(s)-y(t))$ then have a common positive lower bound on a neighborhood of this pair.
\end{thm}

Indeed, for the last assertion, choose a basis from the values of $x$. The positive square root of every $P\in\PP$ maps all these basis vectors to unit vectors, giving a uniform operator norm bound. Hence $\PP$ is compact. Since $Pv=0$ is equivalent to $v^t Pv=0$ for $P\ge0$, the neighborhood assertion follows from compactness and continuity. It remains to prove \eqref{eq:sep}.

\subsection{Jets and ranks}
We first record a smooth substitute for arguments that would require real analyticity of the curves.

\begin{lem}\label{lem:jet}
If a smooth curve $z$ spans $\R^m$ on every open interval, the list
\[
 z,z',\ldots,z^{(m-1)}
\]
is independent on a dense open set. The same assertion in its own dimension holds for every surjective linear image. The velocities on each open interval span at least $m-1$ dimensions.
\end{lem}
\begin{proof}
On an arbitrary interval choose a point where the length $d\le m$ of the longest independent initial list is maximal there. Local spanning gives $d\ge1$. Shrink to an open interval of independence of this list. If $d<m$, the next derivative is a smooth linear combination of the list by a fixed nonzero minor. For every linear functional vanishing on this list at one initial point, its evaluation on $z$ solves a scalar homogeneous linear differential equation of order $d$ with zero initial data. Uniqueness puts the curve in a fixed $d$-plane there, a contradiction. Openness follows from the determinant. A surjective image retains local spanning. Finally integration shows that the values of the curve lie in an affine translate of the span of the velocities, whose linear hull has dimension at most one larger.
\end{proof}

With $S(v,w)=v^tSw$ for $S\in\TT$, differentiation gives
\begin{equation}\label{eq:orth}
 S(z,z^{(j)})=0\quad(0\le j\le3),\qquad S(z',z'')=0 .
\end{equation}
Indeed the first derivative of $S(z,z)=0$ gives $S(z,z')=0$, and the next uses $S(z',z')=0$. Differentiating the velocity equation gives $S(z',z'')=0$, which gives the third-order equation for the position.

\begin{lem}\label{lem:rank}
Every nonzero $S\in\TT$ has rank at least five.
\end{lem}
\begin{proof}
Pass to the quotient by $\ker S$ where the form is nondegenerate. The projected curve is still locally spanning. In dimension $1\le r\le4$, take a point of independence through order $r-1$. Then \eqref{eq:orth} pairs the projected position to zero with an entire basis, contradicting its nonvanishing.
\end{proof}

\subsection{Dimensions up to five}
Fix $s$ where the first $m$ jets of $x$ starting at order zero are independent. By \eqref{eq:orth} the set $\{Px(s):P\in\PP\}$ lies in an affine subspace of dimension at most $m-\min(m,4)$. For $m\le5$ it is therefore a point or compact line segment. Fix one matrix above each of its at most two endpoints.

If $P(x(s)-y(t))=0$, then $y(t)^tPx(s)=1$. For every other matrix the value is at most one by Cauchy--Schwarz on the two unit vectors after applying the square root. Since the functional on the segment is linear, an endpoint also gives equality. For the fixed representative $P_0$ there we get
\[
 P_0^{1/2}y(t)=P_0^{1/2}x(s).
\]
The curve on the left has speed one and hence is locally injective. Its fiber over a point is closed and discrete on the compact parameter circle, thus finite. The union over the two fixed representatives cannot cover that circle. This proves Theorem~\ref{thm:curves} for $m\le5$.

\subsection{The remaining cases}
Let $m=6$. If $\dim\TT\le1$, $\PP$ itself is a point or segment. Its relative interior consists of positive definite matrices, since it contains $I$ and every relative interior point is a positive convex combination of $I$ and a point of $\PP$. For fixed $s$ the equality $x(s)=y(t)$ and the identifications at singular endpoints each account for finitely many $t$, as above. In the next section we treat the more delicate case of an affine plane. Sections~\ref{sec:jets} and \ref{sec:five} will prove $\dim\TT\le3$ and settle equality.

\section[The plane of forms]{An affine plane of admissible forms}\label{sec:plane}
Throughout this section suppose $m=6$, $\dim\TT=2$ and, towards a contradiction, for every $s,t$ some $P\in\PP$ kills
\[
 v(s,t)=x(s)-y(t).
\]
We will show that the boundary of the planar convex set $\PP$ would have to contain a regular arc of rank-three matrices with incompatible velocity conditions.

\subsection{A smooth family of identifications}
There is a nonempty open rectangle of parameters on which
\begin{equation}\label{eq:ind}
 v,\quad x'(s),\quad y'(t)
\end{equation}
are linearly independent. Indeed fix $s$ and project $y(t)-x(s)$ modulo the line spanned by $x'(s)$. This projected vector is nonzero somewhere by local spanning. If dependent with its derivative throughout an interval of nonvanishing, the normalized projected vector is constant there. The original curve would lie in an affine subspace of dimension at most two, contrary to local spanning. Independence persists on a rectangle by continuity. In particular the projective map $(s,t)\mapsto[v(s,t)]$ has differential of rank two there.

\begin{lem}\label{lem:arc}
After reversing the second parameter if necessary, there exist open intervals in $s,c$ and a smooth regular curve $c\mapsto P_c$ of matrices in $\PP$ of constant rank such that
\begin{equation}\label{eq:family}
 P_c\big(x(s)-y(s+c)\big)=0
\end{equation}
on the product of these intervals.
\end{lem}
\begin{proof}
On our rectangle the evaluation map $\TT\to\R^6$, $S\mapsto Sv$, has positive rank since some $S$ sends $v$ to $-v$. If its rank is everywhere one, its kernel line defines a smooth local map $(s,t)\mapsto[S]$ to the projective line $\mathbb P(\TT)$. This follows by solving one nonzero row equation for the ratio of the coefficients of $S$ in a fixed basis. Lemma~\ref{lem:rank} gives $\rank S=5$ since $Sv=0$ for the kernel representative. Thus $[v]$ is locally a smooth function of $[S]$, obtained from a nonzero column of the adjugate. The same column, projectivized on a neighborhood where nonzero, gives a smooth map even off the rank-five locus. This contradicts the rank two of $[v]$.

Restrict to a rectangle where evaluation has rank two. The unique solution $P=P(s,t)\in I+\TT$ to $Pv=0$ depends smoothly on $s,t$, by solving two rows with a fixed invertible minor. It is positive semidefinite by the assumed existence. As $v\ne0$, it belongs to the relative boundary of $\PP$ since the affine functional $B\mapsto v^tBv$ vanishes there and is positive at $I$. Its differential has rank at most one by the inverse function theorem in the affine plane. On the other hand
\[
 P_s v=-P x'(s),\qquad P_t v=P y'(t).
\]
Both right sides are nonzero by \eqref{eq:P}. The differential therefore has constant rank one and neither coordinate vector lies in its kernel.

For a tangent $(ds,dt)$ in this kernel,
$P(x'(s)ds-y'(t)dt)=0$. The kernel of $P^{1/2}$ is the same, so taking norms using \eqref{eq:P} gives $|ds|=|dt|$. The sign of the slope is locally constant. Reverse the parameter of $y$ if necessary so the kernel is spanned by $(1,1)$. In coordinates $(s,c=t-s)$ the derivative with respect to $s$ at fixed $c$ vanishes. Restrict to a product of intervals in these coordinates. Then $P=P_c$ with $P'_c\ne0$, as desired. Take a further interval around a point of maximal matrix rank to make the rank constant.
\end{proof}

\subsection{The rank is forced}
Let $k_0$ be the nullity of $P_c$. Differentiating \eqref{eq:family} with respect to $c$ gives
\[
 P_c y'(s+c)=P'_c(x(s)-y(s+c))\in P'_c(\ker P_c).
\]
For fixed $c$ the inverse image under $P_c$ of this last space has dimension at most $2k_0$, by adding the kernel dimension to that of the target subspace. The vectors $y'(s+c)$ span at least five dimensions by Lemma~\ref{lem:jet}. Hence $k_0\ge3$.

The curve $P_c$ cannot lie in a line on an open subinterval. Otherwise on a smaller interval its points lie between two fixed members on that line, by regularity. A strict convex combination of two positive semidefinite matrices has kernel the intersection of their kernels, since the corresponding quadratic forms are nonnegative. Thus all these interior matrices have the same kernel $K$. Every member of $\PP$ has rank at least two, because the transformed position and velocity of $x$ are orthonormal by \eqref{eq:P} and the derivative of its first identity. Consequently $\dim K\le4$. Fixing $s$ in \eqref{eq:family} would put $y(s+c)$ in $x(s)+K$, whose linear span has dimension at most five.

Now fix a member $P$ on this regular arc. Every supporting line to $\PP$ at $P$ contains the tangent direction, by differentiating the supporting functional on the two-sided arc at its minimum. Hence there is only one such line. If $P+Q$ is singular for a second member, a common nonzero null vector $w$ makes $w^tBw=0$ a supporting line in the plane containing $P,Q$. It is a genuine line because $w^tIw>0$. Choose $Q$ off the tangent line using the preceding noncollinearity. Then $P+Q$ is positive definite, so $\rank P+\rank Q\ge6$. Since the ranks are equal and at most three, both equal three and the entire arc has rank three.

\subsection{A normal form for the plane}
Use new linear coordinates on $\R^6$ given by stacking three-row square-root factors of $P$ and $Q$. More precisely, write $P=B^tB$, $Q=D^tD$ with $B,D$ of size $3\times6$. The map $v\mapsto(Bv,Dv)$ is invertible by positive definiteness of $P+Q$. Thus by congruence we may use
\[
 P=\begin{pmatrix} I_3&0\\0&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}0&0\\0&I_3\end{pmatrix}.
\]
Use these coordinates also for the curves so all pairings are preserved. In particular \eqref{eq:P} still holds for every transformed form.

The tangent matrix at $P$ has zero lower diagonal block. Indeed its quadratic form on any vector in $\ker P$ vanishes, by differentiating a nonnegative function at a two-sided zero. Polarization gives the whole block. This tangent is independent of $Q-P$, whose lower block is $I_3$. Thus all lower diagonal blocks on the affine plane are scalar, as are the upper diagonal blocks by using $Q$. Choose the upper scalar $a$ as one coordinate and a second affine coordinate $h$ vanishing on the line $PQ$. Since the off-diagonal block is zero on this line, the plane reads
\begin{equation}\label{eq:block}
 \begin{pmatrix}
 aI_3 & hD_0\\
 hD_0^t & (1-a+\lambda h)I_3
 \end{pmatrix}
\end{equation}
for a fixed $D_0$ and $\lambda\in\R$.

There is a third member of the arc off $PQ$. If $D_0=0$, every positive semidefinite rank-three member lies in one of the two lines where a scalar block vanishes. A regular arc avoiding their intersection locally lies in one line, which was excluded. Thus $D_0\ne0$. At the third member both scalar blocks must be positive, since a zero diagonal block in a positive semidefinite matrix forces the corresponding off-diagonal block to vanish. Taking the Schur complement and using rank three gives
\[
 h^2 D_0^tD_0=a(1-a+\lambda h)I_3 .
\]
Hence $D_0$ is a positive multiple of an orthogonal matrix. Rotating one block and rescaling $h$, with the corresponding change in $\lambda$, makes $D_0=I_3$.

\subsection{Incompatible frames}
Write $x=(u,w)$ in the final coordinates. Conditions at $P,Q$ give
\[
 |u|=|w|=|u'|=|w'|=1 .
\]
At the third member \eqref{eq:block} gives
\[
 \langle u,w\rangle=\langle u',w'\rangle=-\lambda/2=:\kappa .
\]
If $|\kappa|=1$, the two curves $w$ and $u$ are equal up to a fixed sign, contradicting local spanning of $x$. Replace $w$ by $(w-\kappa u)/\sqrt{1-\kappa^2}$, an invertible change on the pair. Then $u,w$ are orthonormal and so are $u',w'$. With $n=u\times w$, write
\[
 u'=a_1 w+b_1 n,\qquad w'=-a_1 u+c_1 n .
\]
The opposite coefficients follow from differentiating orthogonality. Equal derivative norms imply $b_1^2=c_1^2$, and orthogonal derivatives imply $b_1c_1=0$. Both vanish, so $n'=0$. Even the first projection $u$ lies in a fixed plane of $\R^3$, contradicting Lemma~\ref{lem:jet}. This proves Theorem~\ref{thm:curves} when $\dim\TT=2$.

\section[The jet equations]{Bounding the space of homogeneous forms}\label{sec:jets}
We continue in dimension six. The equations in \eqref{eq:T} say that the quadratic form of $S$ vanishes on all tangent lines to the projectivized curve, since the mixed pairing $S(z,z')$ also vanishes. For background on equations of tangent developables see \cite{EL}. Here the curve is smooth and locally spanning. We derive the needed dimension bound by a local differential argument, including the equality conditions.

\begin{prop}\label{prop:bound}
For a locally spanning smooth curve $x$ in $\R^6$, any space of symmetric forms satisfying $S(x,x)=S(x',x')=0$ identically has dimension at most three. If it has dimension three, then on a nonempty interval the projective curve, in a fixed linear coordinate system and a new parameter, is the rational normal quintic.
\end{prop}

\subsection{Choice of a lift}
By Lemma~\ref{lem:jet}, restrict to an interval on which jets through order five are independent. Reparametrization and multiplication of the position by a nowhere-zero function preserve the homogeneous equations. For the velocity equation this follows by expanding the derivative and using $S(x,x')=0$. We choose a lift and parameter in which the two highest coefficients below order six vanish. This is a local Laguerre--Forsyth normalization, cf.\ \cite{Doub}. We include the coefficients.

Divide the position by the sixth root of the absolute determinant of the six jets. The transformed jet matrix differs by a triangular operation with the same scalar multiplier on all six diagonal entries. Its determinant is constant, and differentiation shows that the coefficient of the fifth derivative in the expansion of the sixth is zero. Denote the lift by $X(t)$ and the fourth derivative coefficient by $A(t)$. Change $t=t(u)$, $r=t'>0$, and take
\[
 z(u)=f(u)X(t(u)),\qquad f=r^{-5/2}.
\]
The determinant acquires the factor $f^6 r^{0+1+\cdots+5}=1$, so the fifth coefficient is still zero. For the fourth coefficient, the $X^{(6)}$ term contributes $r^2 A(t)$ after division by $fr^4$. In the sixth derivative of $X(t(u))$ the $X^{(4)}$ term has multiplier $20r^3r''+45r^2(r')^2$, from one triple or two double derivatives of $t$. The product rule adds the terms with one or two derivatives on $f$. The full coefficient becomes
\begin{align*}
 r^2 A(t)+20\frac{r''}r+45\left(\frac{r'}r\right)^2
       +60\frac{r'}r\frac{f'}f+15\frac{f''}f
  &=r^2 A(t)-\frac{35}{2}\frac{r''}r
                       +\frac{105}{4}\left(\frac{r'}r\right)^2 .
\end{align*}
Set the last expression equal to zero. This is a smooth local system for $(t,r,r')$ near $r=1$ with $t'=r$. Choosing initial $t$ inside the interval and shrinking so $r>0$ gives a lift satisfying
\begin{equation}\label{eq:LF}
 z^{(6)}=a_3 z'''+a_2 z''+a_1 z'+a_0 z
\end{equation}
for smooth functions $a_i$.

\subsection{The differential equation of a form}
For each $S$ write $g_{ij}=S(z^{(i)},z^{(j)})$ and $h=g_{22}$. The pairings are symmetric and
\begin{equation}\label{eq:rec}
 g_{ij}'=g_{i+1,j}+g_{i,j+1}.
\end{equation}
All entries with $i+j\le3$ vanish by \eqref{eq:orth}. The next three diagonals, listing entries up to symmetry and including index six, are
\begin{align}
 (g_{04},g_{13},g_{22})&=(h,-h,h),\nonumber\\
 (g_{05},g_{14},g_{23})&=(5h'/2,-3h'/2,h'/2),\label{eq:table}\\
 (g_{06},g_{15},g_{24},g_{33})&=(0,5h''/2,-4h'',9h''/2).\nonumber
\end{align}
For the first row differentiate $g_{12}=g_{03}=0$. The second follows starting with $g_{22}'=2g_{23}$ and working outwards. For the third row $g_{06}=0$ by \eqref{eq:LF}, so start at $g_{05}'$ and work inwards. Now $g_{16}=-a_3h$, so
\[
 g_{25}=\tfrac52 h'''+a_3h,\qquad
 g_{34}=\tfrac94 h''' .
\]
Using $g_{24}'=g_{34}+g_{25}$ gives
\begin{equation}\label{eq:h}
 -4h'''=(\tfrac94+\tfrac52)h'''+a_3h,\qquad
 h'''=-\tfrac4{35}a_3h .
\end{equation}

The assignment $S\mapsto h$ is injective. If $h\equiv0$, every entry just obtained is zero. Then $g_{26}=0$ by \eqref{eq:LF}, hence $g_{35}=0$ by differentiating $g_{25}$. Differentiating $g_{34}$ gives $g_{44}=0$, and $g_{44}'=2g_{45}$ gives $g_{45}=0$. Finally $g_{46}=0$ by \eqref{eq:LF} and $g_{55}=0$ by differentiating $g_{45}$. Thus every pairing in the jet basis through order five vanishes. Uniqueness for \eqref{eq:h} proves the dimension bound.

\subsection{Equality in the dimension bound}
If the dimension is three, the initial data $(h,h',h'')$ at any fixed point range over all of $\R^3$. Further instances of \eqref{eq:rec} then constrain \eqref{eq:LF}. First
\[
 g_{25}=\tfrac57 a_3h,\qquad g_{34}=-\tfrac9{35}a_3h,
 \qquad g_{26}=\tfrac12 a_3h'+a_2h .
\]
From $g_{35}=g_{25}'-g_{26}$, $g_{44}=g_{34}'-g_{35}$ and \eqref{eq:LF} respectively,
\begin{align*}
 g_{35}&=(\tfrac57 a_3'-a_2)h+\tfrac3{14}a_3 h',\\
 g_{44}&=(a_2-\tfrac{34}{35}a_3')h-\tfrac{33}{70}a_3 h',\\
 g_{36}&=\tfrac92 a_3 h''+\tfrac12 a_2 h'-a_1 h .
\end{align*}
Since $g_{35}'=g_{45}+g_{36}=g_{44}'/2+g_{36}$, comparison of the $h''$ coefficients gives
\[
 \tfrac3{14}a_3=(-\tfrac{33}{140}+\tfrac92)a_3 .
\]
Thus $a_3$ vanishes identically. With this substitution the identity reduces to
\[
 -(a_2h)'=\tfrac12(a_2h)'+\tfrac12a_2 h'-a_1h .
\]
Comparison first at $h'$ and then at $h$ gives $a_2=a_1=0$. Now $g_{45}=0$, so $g_{55}=-g_{46}=-a_0h$. But $g_{55}'=2g_{56}=5a_0h'$ by \eqref{eq:table}. Comparing coefficients of $h'$ gives $a_0=0$. Consequently $z^{(6)}=0$. The coefficient vectors of this degree-at-most-five polynomial lift form a basis by jet independence. In fixed linear coordinates it equals
\[
 Z(t)=(1,t,t^2,t^3,t^4,t^5)^t.
\]
This proves Proposition~\ref{prop:bound}.

\section[The quintic]{The equality case on both curves}\label{sec:five}
Assume now $\dim\TT=3$. Proposition~\ref{prop:bound} gives coordinates using just one interval of $x$. We must also control the other intervals and the entire second curve, for which no parameter relation with the first has been assumed.

\subsection{The kernels of the three-dimensional family}
In the coordinates provided by Proposition~\ref{prop:bound}, consider the polynomial
\[
 F_S(s,t)=S(Z(s),Z(t)).
\]
It is symmetric and of degree at most five in each variable separately. Since the first four derivatives in the second variable, counting order zero, vanish on the diagonal by \eqref{eq:orth} on an open interval, they vanish there as polynomial identities for all $s$. Hence $(s-t)^4$ divides $F_S$. The quotient has degree at most one in each variable, so
\begin{equation}\label{eq:quintic}
 F_S(s,t)=(s-t)^4\big(A+B(s+t)+Cst\big).
\end{equation}
The coefficients of $F_S$ recover the entries of the matrix of $S$. Since $\dim\TT=3$, all polynomials of this form occur.

\begin{lem}\label{lem:ker}
Every singular nonzero real form in \eqref{eq:quintic} has a one-dimensional kernel, whose projective point belongs to the real rational normal quintic
\[
 \Gamma=\{[r^5:r^4s:r^3s^2:r^2s^3:rs^4:s^5]:[r:s]\in\mathbb{RP}^1\}.
\]
\end{lem}
\begin{proof}
Homogenize the polynomial to degree five in each binary variable. For binary column vectors $\xi,\eta$ it becomes
\[
 \det(\xi,\eta)^4\,\xi^t
 \begin{pmatrix}A&B\\ B&C\end{pmatrix}\eta .
\]
A simultaneous invertible binary substitution acts invertibly on the six degree-five monomials and multiplies the determinant factor by a nonzero scalar. It therefore preserves the rank of the associated six-dimensional form and carries the projective monomial curve onto itself over the field in use.

If the binary matrix is nonsingular, work over $\mathbb C$ and choose a basis of two isotropic lines with mutual pairing one. The affine bilinear factor becomes $s+t$. In $(s-t)^4(s+t)$ the six coefficients on the antidiagonal are
\[
 1,\ -3,\ 2,\ 2,\ -3,\ 1,
\]
and all other matrix entries vanish. Thus the six-dimensional form is nonsingular also over $\R$. If the binary matrix has rank one, a real change gives the constant affine factor $1$ up to a nonzero scalar. Then $(s-t)^4$ gives an invertible five-by-five antidiagonal block on the first five coordinates, with last row and column zero. The kernel is the point of the quintic at infinity. Undoing the real change keeps its projective point on $\Gamma$.
\end{proof}

\subsection{From a local lift to a global pair}
At every point of jet independence for either original curve $z$, the images $Sz$ for $S\in\TT$ annihilate four independent vectors by \eqref{eq:orth}. Here they may be viewed as covectors in the new coordinates. These images span a space of dimension at most two, so some nonzero $S$ has $Sz=0$. By Lemma~\ref{lem:ker}, $[z]\in\Gamma$. This holds on a dense set of each curve by Lemma~\ref{lem:jet}, hence everywhere by closedness. This step uses no analytic continuation of projective parameters.

Return to the original Euclidean norm, which in the new coordinates is a fixed positive definite norm. The unit vectors over $\Gamma$ form a single smooth circle. In fact take the binary unit circle, apply the degree-five monomials, and normalize in this norm. The projectivization is an embedding of the real projective line, as is seen by recovering the affine coordinate from a ratio of adjacent monomials in either end chart. The two opposite binary vectors give opposite normalized vectors because the degree is odd. Thus the map from the binary circle is injective, an immersion by its local projective description, and covers all the unit lifts.

Each of $x$ and $y$ has open image in this circle by regularity and closed image by periodicity. Both cover it. Given any position $x(s)$ choose $y(t)=-x(s)$. For every $P\in\PP$ the squared distance under $P^{1/2}$ is then $4$ by \eqref{eq:P}. This finishes the equality case and proves Theorem~\ref{thm:curves}.

\subsection{Application to a space of first eigenfunctions}
We can now prove the first assertion of Theorem~\ref{thm:sep}. Assume $\cU(g)$ is nonempty and let $m=\dim V(g)\le6$. Select finitely many maps $U_1,\ldots,U_d$ whose combined coordinates span $V(g)$. This is possible by choosing a basis from the union of their coordinate sets. The map
\[
 X=d^{-1/2}(U_1,\ldots,U_d)
\]
satisfies \eqref{eq:conformal} by summation. Apply an orthogonal transformation of the target so that the entire space of linear relations among its coordinates occupies the last coordinate directions. Delete those zero components. The remaining $m$ coordinates are a basis of $V(g)$ and still satisfy \eqref{eq:conformal}.

Parametrize the restrictions $x=X|_C$ and $y=X|_D$ by arclength on the domain circles multiplied by $\sigma$. Both have unit speed by \eqref{eq:speed}. A linear relation on any open arc gives a first eigenfunction vanishing on that arc with vanishing normal derivative by \eqref{eq:Stek}. In an isothermal boundary chart its zero extension is weakly harmonic across a smaller arc by integration by parts. Harmonic regularity and interior unique continuation then give zero on the connected surface. Independence of the basis proves local spanning.

Every other $U\in\cU(g)$ is $BX$ for some constant matrix $B$ with $m$ columns. By boundary norm and speed its Gram matrix $P=B^t B$ belongs to \eqref{eq:P}. Therefore Theorem~\ref{thm:curves} gives the stated uniform separation on a product of arcs. In the empty-family case the assertion is vacuous. In particular, whenever $\dim V(g)\le6$, Corollary~\ref{cor:gain} gives a strict gain above the value of this metric by joining any two prescribed distinct circles at suitable points.

\section[Multiplicity]{Multiplicity with arbitrarily many boundary circles}\label{sec:nodal}
The next estimate is used to make the span hypothesis automatic. We give the proof with particular attention to the two-circle torus. Compare \cite{KKP,Jam,Bess}. The argument concerns the upper bound and requires no construction realizing a given multiplicity.

\begin{prop}\label{prop:mult}
For a smooth metric on $N_{\gamma,b}$ with $b\ge1$, the multiplicity of the first positive Steklov eigenvalue satisfies
\[
 \dim E\le
 \begin{cases}
 3&\gamma=0,\\
 4\gamma+2&\gamma\ge1 .
 \end{cases}
\]
\end{prop}

\subsection{Local zeros and nodal domains}
Let $f\in E$ be nonzero. It is smooth up to the boundary by elliptic regularity. At an interior zero, harmonicity in isothermal coordinates gives a finite order $n\ge1$ and leading homogeneous term $\Re(c z^n)$ with $c\ne0$. The local zero set consists of $2n$ arcs emanating from the point. One may see this from a local holomorphic function whose real part is the eigenfunction, or by using the simple zeros of the leading angular function on a small circle.

At a boundary zero take a half-disk chart with $y\ge0$ and center zero. The equation becomes
\[
 \Delta f=0,\qquad f_y(x,0)=-a(x)f(x,0)
\]
with smooth $a$. Put $F=e^{a(x)y} f$. Then $F_y(x,0)=0$, and the even extension of $F$ is $C^2$ because the mixed derivative $F_{xy}$ also vanishes on the line. On the upper half-disk the equation for $F$ has bounded first- and zero-order coefficients after shrinking the chart. Reflection gives
\[
 |\Delta F|\le K(|\grad F|+|F|)
\]
on the full disk. If all jets of $f$ vanished at zero, Taylor's theorem on the upper half-disk would give vanishing of the extension to infinite order. Strong unique continuation \cite{Aron} would force $f$ to vanish identically. Thus there is a first nonzero homogeneous term, of degree $n\ge1$. It is harmonic by the interior equation and has zero normal derivative on the line at leading order. It equals a nonzero multiple of $\Re z^n$.

Consequently the boundary trace has a zero of order $n$, changing sign precisely for odd $n$. There are $n$ interior arcs at the boundary point, with directions strictly inside the half-plane. More explicitly, on $0\le\theta\le\pi$ the function $r^{-n}f(r e^{i\theta})$ tends in $C^1$ to the angular polynomial, whose zeros are simple and away from the endpoints. Taylor's formula with integral remainder extends this rescaled function smoothly in $(r,\theta)$ up to $r=0$. The implicit function theorem gives exactly the indicated arcs and excludes interior singular zeros near the boundary point. Compactness and the interior description now imply finitely many boundary zeros and interior singular zeros. The nodal set is a finite graph, allowing closed components without singular points, since each point has a neighborhood with finitely many incident arcs and the zero set is compact.

There are exactly two nodal domains. The boundary mean zero forces both signs. If there were at least three domains, restrict $f$ to each domain separately and extend by zero. These functions belong to $H^1$ by the local nodal description and the zero trace along interior interfaces. Testing the weak equation with each restriction shows its energy equals $\sigma$ times its boundary squared norm. Each norm is positive, since a restriction of zero energy would be constant on the connected surface. Two such restrictions have zero mixed energy and boundary pairing. A nonzero linear combination of two can be chosen to have zero boundary mean. It attains equality in \eqref{eq:base}, so is harmonic by the variational equation. It vanishes on the unused third domain, a contradiction.

\subsection{The graph on the closed surface}
Collapse each boundary circle to a point to obtain a closed orientable surface $M$ of genus $\gamma$. Take the image $G$ of the zero set. At a touched boundary circle its collapsed vertex has degree the sum of the boundary orders of the zeros on that circle. This sum is even since sign changes occur at odd orders, and is at least two. In a sufficiently thin collar, every incident arc meets each parallel circle once and transversely, by the boundary directions above. Thus the graph is locally a finite star after collapse. An untouched circle contributes a point in the complement. Its collar has constant sign. The complement $M\setminus G$ has exactly two components, since removal of the boundary from each nodal domain preserves connectedness and filling a puncture from an untouched circle joins no distinct domains. Add a degree-two vertex to any circular graph component needing one.

A regular neighborhood of $G$ retracts onto the graph. The complementary compact surfaces with boundary have Euler characteristic at most one each. Thus
\begin{equation}\label{eq:euler}
 2-2\gamma\le \chi(G)+2
    =2+\sum_{w\in G\ {\rm vertex}}\big(1-\deg(w)/2\big).
\end{equation}
All summands are nonpositive. At an interior zero of order $n$ the contribution is $1-n$, so $n\le 2\gamma+1$. If equality holds then all other vertices have degree two and the complementary surfaces are disks. The graph is connected, since attaching each of the two disks along its single boundary to the regular neighborhood cannot join different components of that neighborhood. For $\gamma\ge1$, suppressing degree-two vertices gives a bouquet of $2\gamma+1$ loops based at the high-order zero. The loop classes generate $H_1(M;\Z)$, because filling the two disks introduces only relations.

\subsection{The rotation at an interior zero}
Fix an interior point $o$ and an oriented isothermal chart there. A harmonic function has one real constant coefficient and two real coefficients at each strictly positive degree in its harmonic expansion. Thus vanishing to order at least $n$ at $o$ imposes at most $1+2(n-1)$ linear conditions. In genus zero an eigenspace of dimension at least four would give a nonzero member vanishing to order at least two, contradicting \eqref{eq:euler}.

Let $\gamma\ge1$ and put $n=2\gamma+1$. If $\dim E\ge4\gamma+3$, there is at least a two-dimensional subspace vanishing to order at least $n$. Its degree-$n$ coefficient map is injective by the upper order bound, so we can choose $f_0,f_1$ with leading terms $\Re z^n,\Im z^n$. The family
\[
 f_\theta=(\cos\theta)f_0+(\sin\theta)f_1
\]
has leading term $\Re(e^{-i\theta}z^n)$ for every $\theta$. Each graph on $M$ is the bouquet just described. Its $2n$ outgoing directions at $o$ have angles
\begin{equation}\label{eq:rays}
 \frac{\theta+\pi/2+j\pi}{n},\qquad 0\le j<2n .
\end{equation}
For each direction follow the corresponding oriented edge from $o$ until it returns there. Denote its class in $H_1(M;\Z)$ by $h_j(\theta)$, using the continuously moving labels of \eqref{eq:rays}.

\begin{lem}\label{lem:continuity}
Each $h_j$ is locally constant, including at parameters with a boundary zero of order two.
\end{lem}
\begin{proof}
Fix $\theta_0$. Excise a small disk about $o$ and small disks about the collapsed boundary points, the latter given by collars and their tips. At $o$ the rescaled angular expansion is uniform for $\theta$ near $\theta_0$. The small circle therefore has $2n$ transverse intersections tracking the indicated rays, joined to $o$ by the corresponding short arcs. For a boundary circle untouched at $\theta_0$ the collar can be chosen free of zeros, a property persisting by compactness on the original surface. At a touched circle the total degree is two by equality in \eqref{eq:euler}. The collar circle can thus be chosen with exactly two transverse intersections. They persist for nearby $\theta$ with no additional intersections, by the implicit function theorem and compactness.

In the fixed compact region left after excision the zero set at $\theta_0$ is regular with transverse boundary intersections. For nearby parameters its arcs deform continuously with the same incidence. To see this, take thin disjoint tubular neighborhoods of the compact arcs, with transverse fibers tangent to the boundary at the endpoints. The derivative along these fibers is bounded away from zero after shrinking. The zero sets are graphs there, and the remaining compact set is bounded away from zero. There is no closed regular component isolated from $o$, by connectedness of the full graph.

Inside each disk of a touched collar the two intersections must be joined to one another. There can be no branch vertex or degree-one vertex there, and no separate component by the bouquet description for each nearby parameter. The joining path is unique in the graph and has a fixed homotopy class in the disk when the endpoints slide along small intervals. This argument also applies when a zero of order two splits into two boundary zeros or moves off the boundary. Thus the resulting based loop, followed from a chosen ray, has locally constant homology in the fixed surface $M$.
\end{proof}

Now $f_\pi=-f_0$ gives the same graph, and the ray labeled $j$ at $\pi$ is that labeled $j+1$ at zero, indices modulo $2n$. Hence
\[
 h_j(0)=h_j(\pi)=h_{j+1}(0)
\]
for every $j$. The two outgoing half-edges of each loop give opposite homology classes, so this common class is killed by two. But $H_1(M;\Z)\cong\Z^{2\gamma}$ is torsion-free and nonzero. The classes cannot all vanish because they generate. This contradiction proves Proposition~\ref{prop:mult}.

\section[Attainment]{Attainment and the genus-two comparisons}\label{sec:end}
By Proposition~\ref{prop:mult} every first Steklov eigenspace in genus one has dimension at most six, for every positive number of boundary circles. In genus zero the bound is three. Since $V(g)\subset E$, the application of Theorem~\ref{thm:curves} in Section~\ref{sec:five} proves the remaining assertion of Theorem~\ref{thm:sep}. Constant rescaling of the metric has no effect on the eigenmaps in \eqref{eq:conformal}. The family in \cite[Conjecture 0.1]{Pgeo} consists of conformal harmonic maps into the ball satisfying exactly the boundary conditions \eqref{eq:Stek} and unit boundary norm. Thus our separation assertion applies to that family.

\subsection{Smooth representatives and topology}
If Theorem~\ref{thm:compact} gives an induced metric with interior branch points, take a smooth metric $g_0$ in the underlying conformal class. The induced boundary density relative to $ds_{g_0}$ is smooth and positive. Indeed the squared norm of the free boundary map is subharmonic, strictly smaller than one inside and one on the boundary, so its outward derivative is positive by the Hopf lemma. The normal derivative of the map is therefore nonzero, as is its tangential derivative by conformality. Extend the logarithm of the boundary density smoothly to the surface and multiply $g_0$ by the exponential of twice this extension. This preserves both the required boundary measure and the conformal Dirichlet energy. Isolated interior zeros of the original conformal factor have no effect on this energy. Equivalently a point has zero $H^1$ capacity in two dimensions, by the logarithmic cutoff of \eqref{eq:cut} on a full disk with twice the energy. Applying that cutoff first to bounded smooth functions and using density gives the same variational domain. Thus a smooth representative attains the same value and the given map still uses first eigenfunctions.

Attaching a rectangle along two intervals decreases Euler characteristic by one. In the orientable attachment between distinct circles, cutting out one interval from each circle and joining the four ends by the free sides merges those two circles. On one circle the orientation-compatible attachment splits the circle into two. Using $2-2\gamma-b$ gives the changes
\[
 (\gamma,b)\mapsto
 \begin{cases}
 (\gamma+1,b-1)&\text{on distinct circles},\\
 (\gamma,b+1)&\text{on one circle}.
 \end{cases}
\]

\subsection{Induction with both comparisons}
The disk admits a maximizer by Weinstock's theorem \cite{Wein}. Suppose attainment holds for $N_{0,b}$. Apply Corollary~\ref{cor:same} at a smooth maximizing representative, rescaled to boundary length one. This gives $\Sigma(0,b+1)>\Sigma(0,b)$, the sole required comparison for $N_{0,b+1}$. Theorem~\ref{thm:compact} proves attainment there. Thus we have all genus-zero starting metrics.

Now fix $\gamma=1$ or $2$ and suppose attainment holds in genus $\gamma-1$ for every positive number of boundary components. For any $b\ge1$ take a maximizing metric on $N_{\gamma-1,b+1}$. There are at least two circles. Theorem~\ref{thm:sep} and Corollary~\ref{cor:gain}, applied to a single square between two of them, give
\[
 \Sigma(\gamma,b)>\Sigma(\gamma-1,b+1).
\]
At $b=1$ this suffices in Theorem~\ref{thm:compact}. For each subsequent $b$ use attainment at $N_{\gamma,b-1}$ and Corollary~\ref{cor:same} to obtain the other strict comparison. Applying Theorem~\ref{thm:compact} again proves attainment at $N_{\gamma,b}$. This completes the induction first for $\gamma=1$ and then for $\gamma=2$, including \eqref{eq:gap} for every $b$.

Finally, in genus two Proposition~\ref{prop:mult} bounds the dimension of the eigenspace by ten. An orthogonal transformation removes redundant coordinates of the immersion as in Section~\ref{sec:five}, giving the target bound in Theorem~\ref{thm:main}.

\subsection{What the dimension hypothesis controls}
There is a slightly more general consequence for further comparisons. If a maximizing metric on $N_{\gamma,b+1}$ has $\dim V(g)\le6$, then
$\Sigma(\gamma+1,b)>\Sigma(\gamma,b+1)$, regardless of its full first multiplicity. If such a metric exists for every $b\ge1$ at a fixed genus $\gamma$, the same induction gives attainment for every $N_{\gamma+1,b}$. In particular, obtaining this conclusion in genus three by that criterion would require additional information in genus two. The multiplicity estimate ten alone does not imply the bound on $V(g)$. The use of dimension six is confined to the simultaneous separation argument. The energy calculation, the dual formula and the same-circle comparison hold for arbitrary finite first multiplicity. Appendix~\ref{sec:second} gives a second proof of strict improvement under separation, including strips whose aspect ratio grows faster than the logarithmic scale of Theorem~\ref{thm:split}.

\appendix
\section[A second comparison]{A direct comparison for longer strips}\label{sec:second}
For the strict inequalities alone one can avoid the expansion of the multiple eigenvalue. We give a second argument that allows strips substantially longer relative to their width. It also shows how simultaneous separation enters when only part of the first eigenspace distinguishes the marked points.

Fix $0<\alpha<1$. Keep the coordinate intervals and construction of Section~\ref{sec:model}, now with
\[
 \tau=a^\alpha,\qquad \rho_{i,a}\ge1,\qquad
                 a^\alpha\rho_{i,a}\longrightarrow0.
\]
The length of a strip can, for instance, equal $a^{1-\delta}$ for any fixed $0<\delta<\alpha$. Use the measure \eqref{eq:weight} at the new $\tau$. The smoothing proof of Lemma~\ref{lem:smooth} still applies separately on each joined surface.

\begin{prop}\label{prop:long}
Suppose no $U\in\cU(g)$ identifies every marked pair. For any fixed $T>0$ there are fixed smooth variations $H,\phi$ for which
\[
 \lambda_{1,a}>\sigma+Ta^\alpha
\]
for all sufficiently small $a$. The conclusion also holds after a suitable smooth positive approximation of the boundary measure on each surface.
\end{prop}

\begin{proof}
Let
\[
 E_0=\{f\in E:f(p_i)=f(q_i)\text{ for every }i\}.
\]
If $E_0$ is nonzero we can choose $H,\phi$ such that
\begin{equation}\label{eq:restricted}
 A_{H,\phi}(f)>T\|f\|_\mu^2\qquad(0\ne f\in E_0).
\end{equation}
Indeed apply Lemma~\ref{lem:dual} on $E_0$ to the subspace of restricted variations and zero cost. A positive semidefinite trace-one annihilator would give coordinate functions in $E_0$ satisfying \eqref{eq:conformal} by exactly the two tests of Proposition~\ref{prop:formula}. This violates the hypothesis, so the empty minimum permits any prescribed $T$. For $E_0=0$ take $H,\phi$ both zero.

Suppose along a sequence $a\downarrow0$ the asserted bound fails. Take a first eigenfunction of weighted mean zero and second moment one and restrict it to $u$ on $N$. Uniform ellipticity and the fixed retained arc again give a bounded $H^1(N)$ norm. Choose a finite exponent
\[
 p>\max\{2/\alpha,\,2/(1-\alpha)\}.
\]
The continuous trace into $L^p(\partial N)$ gives an $O(a^{1-2/p})=o(\tau)$ bound for the integral of $u^2$ on removed intervals, and the analogous estimate for $|u|$. Therefore the old mean is $O(\tau)$ and
\[
 \Var_\mu(u)=1-\tau\int_{\partial N}\phi u^2\dm+o(\tau).
\]
By \eqref{eq:energy} and the assumed upper bound,
\begin{equation}\label{eq:small}
 0\le D_0(u)-\sigma\Var_\mu(u)+D_R
       \le\tau\big(T-A_{H,\phi}(u)\big)+o(\tau).
\end{equation}
In particular $D_R=O(\tau)$. The proof of Lemma~\ref{lem:approx} by the fixed spectral gap gives $\|u-v\|_{H^1}=O(\sqrt\tau)$ for the boundary projection $v\in E$. After extraction, $v$ tends smoothly to a unit vector $f\in E$.

On an interval of coordinate length $a$, the average of $u-v$ in absolute value is bounded by
\[
 K a^{-1/p}\|u-v\|_{H^1(N)}
     =O(a^{\alpha/2-1/p})=o(1).
\]
This uses equivalence of coordinate and metric arclength on the fixed charts. The two end averages of $u$ on the $i$th rectangle differ by at most $\sqrt{\rho_{i,a}D_R}=o(1)$, by integrating the derivative of its width average. Thus $f(p_i)=f(q_i)$ for every $i$ and $f\in E_0$. If $E_0=0$ this is already impossible. Otherwise divide \eqref{eq:small} by $\tau$ and pass to the limit by strong $H^1$ convergence. We get $A_{H,\phi}(f)\le T$, contradicting \eqref{eq:restricted}. The strict inequality at fixed $a$ persists under sufficiently close smoothing.
\end{proof}

This comparison gives an independent route from Theorem~\ref{thm:sep} to \eqref{eq:gap}. The quantifier on $T$ does not assert an unrestricted growth rate for any one variation. The chosen variation and the threshold on $a$ may both depend on $T$.

\subsection{A simultaneous two-strip estimate}
For comparison, with two strips there is an elementary construction on distinct circles requiring no multiplicity bound. Take arclength parametrizations $p(s),q(t)$ near arbitrary points on the two circles. Use the pairs
\[
 (p(0),q(0)),\qquad (p(h),q(2h)),
\]
where $h>0$ is small and fixed. For each $U\in\cU(g)$ write
\[
 d_0=|U(p(0))-U(q(0))|,\qquad
 d_1=|U(p(h))-U(q(2h))|.
\]
The speed identity and the uniform second derivative bound from Corollary~\ref{cor:same} give
\begin{align*}
 d_0+d_1
 &\ge |U(q(2h))-U(q(0))|-|U(p(h))-U(p(0))|\\
 &\ge 2\sigma h-2Kh^2-\sigma h
 \ \ge\ \sigma h/2
\end{align*}
for all sufficiently small $h$. Consequently $d_0^2+d_1^2\ge\sigma^2h^2/8$. For square strips the optimal coefficient in \eqref{eq:formula} is at least $\pi\sigma^2h^2/16$, and for the longer rectangles Proposition~\ref{prop:long} applies. These two estimates use the same fixed four points.

The first attachment merges the circles and the second splits the merged circle. Together they pass from $(\gamma,b)$ to $(\gamma+1,b)$, so a starting maximizing metric gives a strict comparison at unchanged boundary count for $b\ge2$. Theorem~\ref{thm:compact} requires a comparison that \emph{reduces} the boundary count by one. The two-strip estimate explains why the single-pair assertion in Theorem~\ref{thm:sep} has a stronger topological consequence.

\end{document}